\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=.95in,top=.82in,bottom=.82in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{fvextra}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,booktabs,tabularx}
\usepackage[colorlinks=true,linkcolor=teal!75!black,urlcolor=teal!75!black]{hyperref}
\newcommand{\proofrepo}[1]{\href{https://github.com/robinarelliott/gromov-filling-area-lean/tree/7125c395d135aa86b8dd447774d25e5e0c7c681e}{#1}}

\hypersetup{pdfauthor={Robin Elliott},
  pdftitle={Signed coarea bounds for Gromov's filling area conjecture}}
\definecolor{muted}{HTML}{46575D}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Ztwo}{\mathbb{Z}/2\mathbb{Z}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{16}{19}\selectfont\bfseries Signed coarea bounds for Gromov's filling area conjecture}\\[7pt]
{\large Robin Elliott}\\[4pt]
{\small 30 November 2026}
\end{center}

\begin{abstract}
Every compact Riemannian surface that isometrically fills the circle of length
\(2\pi\) has area at least \((2395288871/3855931392)\pi^2\approx6.130958\).
We give two finite certificates. A compact table on 24 antipodal pairs gives
\(6.066030\) to six decimal places, and a construction on 96 pairs gives the
stronger bound. Both apply to orientable and nonorientable fillings.
Using a signed norm estimate with 56 antipodal pairs, Tang reported
a lower bound of approximately \(6.0657\) for orientable fillings of arbitrary
genus~\cite{tang}. Our reflection argument converts his norm estimate into
a bound on the sum of absolute Jacobians. Coarea and winding number modulo two then
give the area inequality. We include the 24-pair weights and Python verifier
in the appendices and supply the 96-pair coefficients and exact replay code
as an electronic supplement.
GPT-6.2 Astra and GPT-6.2 Sol were used in this work.
\end{abstract}

\section*{Introduction}
In~\cite{gromov}, Gromov conjectured that every orientable isometric filling of the circle of
length \(2\pi\) has area at least \(2\pi\), the area of the unit hemisphere.
The sharp bound is known for disks~\cite[pp.~59--60]{gromov} and for
orientable genus-one fillings~\cite{bangert}. The table compares lower
bounds for isometric fillings of the full circle across arbitrary genera.

\begin{center}
\small
\renewcommand{\arraystretch}{1.07}
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{@{}l
  >{\raggedright\arraybackslash}p{.147\linewidth}
  >{\raggedright\arraybackslash}p{.182\linewidth}
  c
  >{\raggedright\arraybackslash}p{.128\linewidth}
  c
  >{\raggedright\arraybackslash}X@{}}
\toprule
Year/month & Authors & Bound on area &
\shortstack{\footnotesize Includes\\\footnotesize nonorientable\\\footnotesize fillings?}
& Method & \shortstack{\footnotesize \# pairs of\\\footnotesize antipodal\\\footnotesize points used} & Caveats \\
\midrule
1983 & Gromov~\cite{gromov} & \(\ge\pi\) &
\(\checkmark\) & Flat-domain comparison & \textemdash & \\
2004/05 & Ivanov and Katz~\cite{ivanovkatz} &
\(\ge\pi^2/2\approx4.9348\) &
\(\checkmark\) & Two distance coordinates & 2 & \\
2026/02 & Briggs and Wells~\cite{briggs} &
\(\ge\sqrt{3}\pi^2/4\approx4.2737\) &
\(\checkmark\) & Menger's theorem & \textemdash & \\
2026/09 & Chen, Li and Zhong~\cite{chen} &
\(\ge14\zeta(3)/\pi\approx5.3568\) &
\(\checkmark\) & Fourier Jacobians & All & \\
2026/09 & Chen, Li and Zhong~\cite{chen} &
\(>270077/50000\) \((\approx5.4015)\) &
\(\boldsymbol{\times}\) & Cubic Fourier term & All & \\
2026/10 & Z\"ust~\cite{zuest} &
\(\ge11\pi^2/20\approx5.4283\) &
\(\checkmark\) & Polyhedral calibration & 4 & \\
2026/11 & Tang~\cite{tang} & \(\ge C_{\mathrm{Tang}}\approx6.0657\) &
\(\boldsymbol{\times}^{*}\) & Antipodal forms & 56 &
Reported. Appendix~A supplement unavailable. \\
2026/11 & \textemdash & \(\ge \frac{587\,145\,653}{955\,302\,768}\,\pi^2\)\newline\(\approx6.0660\) &
\(\checkmark\) & Signed coarea & 24 &
Weights in appendix. \\
2026/11 & \textemdash & \(\ge C_{96}\)\newline\((\approx6.1310)\) &
\(\checkmark\) & Signed coarea & 96 & Exact replay in supplement. \\
\bottomrule
\end{tabularx}

\smallskip
\begin{minipage}{\linewidth}
\footnotesize \emph{All} denotes the continuum of antipodal pairs. A dash indicates no fixed count.
\(^{*}\) This paper shows that Tang's method extends to nonorientable fillings, conditional on his finite certificate (Proposition~5.1).
\end{minipage}
\end{center}

\newpage
\begin{theorem}\label{thm:main}
Let \(M\) be a compact connected Riemannian surface with one boundary
component of length \(2\pi\). For \(n\in\{24,96\}\), let
\(p_0,\ldots,p_{2n-1}\) be equally spaced boundary points in arclength order.
If \(d_M(p_i,p_{i+n})=\pi\) for \(0\le i<n\), then
\(\Area(M)\ge C_n\), regardless of orientability, where
\[
 C_{24}=\frac{587\,145\,653}{955\,302\,768}\,\pi^2\approx6.066030,
 \qquad
 C_{96}=\frac{2\,395\,288\,871}{3\,855\,931\,392}\,\pi^2\approx6.130958 .
\]
In particular, every isometric filling of the full circle satisfies the
96-pair bound.
\end{theorem}

Z\"ust~\cite[\S4]{zuest} represents the circle by centered distances to
equally spaced anchors in a maximum-norm space. The resulting polygon
projects onto the boundary of a rectangle in each pair of coordinates.
We extend these coordinates to the filling using half the difference
of the distances to opposite anchors. Tang's signed norm estimate
\eqref{eq:tang-norm} controls the weighted Jacobians. The area formula
and mod-two winding yield the same bound for nonorientable fillings.

\section{Distance coordinates and boundary action}

Put \(h=\pi/n\) and use indices modulo \(2n\). Define
\[
 f_i(x)=\tfrac12\bigl(d_M(x,p_{i+n})-d_M(x,p_i)\bigr),\qquad X_i=f_i/h.
\]
Each \(f_i\) is 1-Lipschitz, \(f_{i+n}=-f_i\), and
\(|f_i|\le\pi/2\) by the triangle inequality.
The anchor spacing gives \(|X_{i+1}-X_i|\le1\), including the
last step to \(X_n=-X_0\). For a boundary point \(p\), the upper bounds by
shorter boundary arcs and the inequality \(d_M(p_i,p)+d_M(p,p_{i+n})\ge\pi\)
force both boundary distances to equal those on the circle. Thus
\(f_i(p)=\pi/2-d_{S^1}(p,p_i)\).

For \(i<j\) and \(d=j-i\), the boundary map \((X_i,X_j)\) traverses the
boundary of
\[
 R_d=\{(s,t):|s-t|\le d,\ |s+t|\le n-d\}
\]
once counterclockwise. Its four straight edges join the images of
\(p_i,p_j,p_{i+n},p_{j+n}\), in that order. Partition \([-n/2,n/2]\) into \(m\) equal intervals
\(I_a\) (with endpoints omitted), numbered from \(a=0\) to \(m-1\).
The 24-pair table uses \(m=48\), and the 96-pair table uses \(m=96\).
For physical weights \(w_{d,a,b}\), the unnormalized boundary action is
\begin{equation}\label{eq:action}
 \mathcal B=h^2\sum_{d=1}^{n-1}(n-d)
   \sum_{a,b=0}^{m-1} w_{d,a,b}\,|R_d\cap(I_a\times I_b)| .
\end{equation}

\section{Coarea with signed weights}

We give the argument for any \(n\) and any finite interval grid in the
distance coordinates so that it applies to both examples and to the comparison with Tang below.
At a point with labels \(a_i\), let \(W\) be the skew-symmetric matrix with
\(W_{ij}=w_{j-i,a_i,a_j}\) for \(i<j\). For a fixed profile we seek a
number \(B\) such that for all planar vectors \(v_i\) in the unit disk,
\begin{equation}
 \left|\sum_{i<j}W_{ij}\det(v_i,v_j)\right|\le B.
 \label{eq:norm}
\end{equation}
Coefficients incident to a coordinate on a grid line are set to zero.

Tang~\cite[Proposition~3.1]{tang} bounds the signed norm, the maximum of
the left side of \eqref{eq:norm} over all tuples of unit-disk vectors.
For a real diagonal matrix \(D\), his estimate is
\begin{equation}\label{eq:tang-norm}
 D+\frac{\mathrm i}{2}W\succeq 0
 \quad\Longrightarrow\quad
 \max_{\lvert v_i\rvert\le 1}
 \left|\sum_{i<j}W_{ij}\det(v_i,v_j)\right|
 \le \operatorname{tr}D.
\end{equation}

\begin{lemma}\label{lem:rows}
The bound \eqref{eq:norm} implies
\[
 \frac12\sum_i\left|\sum_j W_{ij}\det(v_i,v_j)\right|\le B.
\]
\end{lemma}
\begin{proof}
Write \(R_i=\sum_jW_{ij}\det(v_i,v_j)\) and split the indices into
\(P=\{i:R_i\ge0\}\) and \(N=\{i:R_i<0\}\). In the expansion of
\(\frac12(\sum_{i\in P}R_i-\sum_{i\in N}R_i)\), the terms crossing
between \(P\) and \(N\) cancel. The surviving terms are the signed sum
within \(P\) minus the signed sum within \(N\).
Reflect the vectors in \(N\) across a fixed line. Form a second vector
tuple by also negating all the reflected vectors. Both operations preserve
the individual lengths. The average of the two signed sums in
\eqref{eq:norm} preserves the \(P\) terms, reverses the \(N\) terms,
and cancels the terms crossing between the groups. The average therefore
equals \(\frac12\sum_i|R_i|\) and is at most \(B\).
\end{proof}

For an interval \(hI_b=(\ell_b,r_b)\), put
\(P_b(s)=\min\{\max\{s-\ell_b,0\},r_b-\ell_b\}\).
For fixed \(i,a\) define the Lipschitz function
\[
 H_{i,a}=\sum_{j\ne i}\sum_b w_{ij}^{ab}P_b(f_j),\qquad
 w_{ij}^{ab}=
 \begin{cases}w_{j-i,a,b},&i<j,\\-w_{i-j,b,a},&j<i.\end{cases}
\]
On \(\{f_i\in hI_a\}\), the coefficient of \(\dd f_i\wedge\dd H_{i,a}\)
in a local orthonormal frame is \(R_i\) with \(v_i=\nabla f_i\).
The differential of a Lipschitz function vanishes almost everywhere on
each of its level sets, so this also gives the convention on grid lines.

For \(t\in(-\pi/2,\pi/2)\), the boundary fiber \(f_i=t\) consists of two
points \(p_t,q_t\), on the increasing and decreasing arcs, respectively.
Every point \((t,y)\) with \(y\) strictly between \(H_{i,a}(p_t)\) and
\(H_{i,a}(q_t)\) has a preimage under \((f_i,H_{i,a})\).
Indeed, a vertical ray from \((t,y)\) meets the boundary image once, giving
winding number one modulo two. If the point were missed, radial projection
would extend this map to \(M\), although the boundary class maps to zero
in \(H_1(M;\Ztwo)\) by the relative fundamental class.
Apply scalar coarea first to \(f_i\) and then to \(H_{i,a}\) on
the level set \(f_i=t\). Equivalently, apply the area formula to
\((f_i,H_{i,a})\). With \(N_{i,a}(t,y)\) denoting the number of
preimages of \((t,y)\), this gives the equality below. The winding
argument gives the inequality by ensuring at least one preimage for
every height between the two boundary values.
\begin{align}
 \int_{\{f_i\in hI_a\}}|\dd f_i\wedge\dd H_{i,a}|
 &=\int_{hI_a}\int_{\mathbb R}N_{i,a}(t,y)\,\dd y\,\dd t \notag\\
 &\ge\int_{hI_a}|H_{i,a}(p_t)-H_{i,a}(q_t)|\,\dd t .
 \label{eq:coverage}
\end{align}
Here the boundary circle is parametrized by increasing arclength, and
the argument uses its orientation alone.

The right side of \eqref{eq:coverage} bounds
\(-\int_{\partial M}H_{i,a}\,\dd P_a(f_i)\) from above by changing
variables on the two arcs. Boundary integration by parts converts this
quantity to
\(\sum_{j,b}w_{ij}^{ab}\int_{\partial M}P_a(f_i)\,\dd P_b(f_j)\).
For \(i<j\), this last integral is
\(h^2|R_{j-i}\cap(I_a\times I_b)|\) by Green's theorem on the
boundary parallelogram. The terms with \(i>j\) give the same contributions
after reversing the pair. Summing \eqref{eq:coverage} over \(i,a\)
and dividing by two yields
\begin{equation}\label{eq:area}
 \frac12\int_M\sum_i|R_i|\,\dd A\ \ge\ \mathcal B .
\end{equation}
In particular, a uniform bound \(B\) in \eqref{eq:norm} gives
\(B\Area(M)\ge\mathcal B\) by Lemma~\ref{lem:rows}.

\section{The compact 24-pair coefficient table}\label{sec:coupling}

Divide \( [-12,12]\) into 48 intervals of width \(1/2\). For a pair
cell with labels \(a,b\in\{0,\ldots,47\}\), put
\(r=\min(a,b,47-a,47-b)\) and \(\ell=\min(d,24-d)\). Choose the
number \(m\) of bins used for this pair by
\[
 m=\begin{cases}
 48,&r<3\ \text{or }(r=3\ \text{and }\ell\le4),\\
 24,&\text{otherwise if }r<6,\\
 12,&\text{otherwise}.
 \end{cases}
\]
At that resolution put \(u=\lfloor ma/48\rfloor,\ v=\lfloor mb/48\rfloor\)
and \(\bar u=m-1-u\). Replace \((d,u,v)\) by the lexicographically least
triple in its orbit under exchange of \(u,v\), simultaneous reflection,
and \((d,u,v)\mapsto(24-d,v,\bar u)\). Prefixing this triple with \(m\)
gives the key. There is one exception: when \(r\ge12\) and \(d\) is
odd, use the key \((12,\ell,-1,-1)\). Keep only keys occurring on cells
of positive intersection area with \(R_d\).

The weights are integer numerators divided by \(2048\). For the six
exceptional keys the numerator is the nearest integer to
\(8192\sin(\pi\ell/24)\). In increasing order of odd \(\ell\) these
numerators are \(1069,3135,4987,6499,7568,8122\).
For the other 391 keys, we specify 16 of the 26 integer mantissas and
obtain the remaining ten by linear interpolation and rounding. Each key
selects a mantissa, a power of two and a sign. Appendix~\ref{app:data}
gives the interpolation nodes and their values, the lookup tables and the rounding convention.

\section{Exact verification for twenty-four pairs}\label{sec:verify}

For a profile of bin labels \(a_0,\ldots,a_{23}\) on the finest grid,
the step size is at most two and \(a_{24}=47-a_0\). Define its depth
as \(\min_i\min(a_i,47-a_i)\). On grid lines a perturbation toward a
generic interior point of the profile polytope preserves all open-cell
labels. Gradients of coordinates on grid lines vanish almost everywhere
on those level sets. We may therefore use a neighboring open profile
in the norm test with the corresponding vectors set to zero.

\paragraph{Covering the profiles.}
Extend a word of bin labels by its reflected copy, so that shifting
past the last anchor changes the sign of a coordinate. Signed cyclic
shifts and reversal preserve the norm (reversal can change the sign
of \(W\)). Each doubled word therefore has a representative starting
at its least bin. The following partition specifies the grids on which
the matrices can be read.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Finest-grid depth & Matrix labels & Enumeration\\
\midrule
0--3 & 48 bins & 24 half-unit labels, steps at most 2\\
4--5 & 24 bins & 24 unit labels, steps at most 1\\
6--11 & 12 bins & 24 coarse labels admitting a unit-label lift\\
12 or more & 12 bins & two 12-anchor parity blocks\\
\bottomrule
\end{tabular}
\end{center}

The middle ranges can be enumerated with harmless overlap.
For the third row, unit depth is 3, 4 or 5. A lexicographically least
coarse representative starts at coarse bin 1 or 2. If it starts at
bin 1 its initial unit label must be 3. If it starts at bin 2 the
initial unit label can be either 4 or 5. Clamping every unit label
to \([5,18]\) preserves its coarse bin in this case, preserves the step
bound and commutes with reflection \(u\mapsto23-u\). Thus root 5
covers both choices. For each root used by the checker,
propagate the interval of reachable unit labels, expanding by one
at every step, intersecting with the next coarse bin and imposing
reachability of the reflected root at step 24. Reachable integer labels
form an interval, so this procedure covers every lift. In the last row,
the two parity words each have coarse steps of at most one and end at
the reflected initial label after twelve steps.

\paragraph{The central norm test.}
Order the even coordinates first. The off-diagonal block of \(W\) is a
fixed matrix \(C\), since the six odd-gap coefficients in this range
depend only on the gap. The two diagonal blocks \(V_e,V_o\) depend on
their respective parity words. Choose a rational symmetric matrix \(R\)
and check exactly that
\[
 \begin{pmatrix}R&C\\C^{\mathsf T}&R\end{pmatrix}\succeq0 .
\]
The checker uses the symmetric Toeplitz matrix \(2048R_{ij}=q_{|i-j|}\),
where
\[
(q_0,\ldots,q_6)=(8204,7912,7094,5792,4096,2120,0),\qquad
q_{12-k}=-q_k\quad(1\le k\le5).
\]
The sign rule makes \(R\) invariant under a cyclic shift with an
antipodal sign change at the wrap. Reversing the coordinates also
preserves \(R\). Thus the same allowance applies to every member of a
parity representative's orbit. The checker certifies the displayed
block inequality by the positivity test below.
Conjugating by a constant phase on the odd
block replaces \(C\) by \(\mathrm iC\). For each of the 4,641 parity
representatives, find a diagonal \(D_P\) with
\(D_P+\mathrm iV_P-R\succeq0\) and \(\operatorname{tr}D_P\le U\).
Adding these two block inequalities to the cross-block inequality gives
\(D+\mathrm iW\succeq0\) with \(\operatorname{tr}D\le2U\). This proves
\eqref{eq:norm} by \eqref{eq:tang-norm}. For the first three depth ranges the checker
applies the trace bound directly to each 24-coordinate matrix.
On the 48- and 24-bin grids, it skips a profile only when every
upper-triangular coefficient matches one already checked on that grid.

\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Profile family & Matrices checked\\
\midrule
48-bin labels & 28,260\\
24-bin labels & 24,155\\
12-bin labels with a unit-label lift & 544,419\\
Central parity blocks & 4,641\\
\midrule
Total & 601,475\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{One positivity test.}
For each local matrix the verifier proposes an integer diagonal within
the trace budget. The proof uses only the budget and the following
positivity test on the resulting Hermitian matrix. After multiplication
by a positive integer scale, write the matrix at one elimination step as
\[
 \begin{pmatrix}p&z^*\\z&H\end{pmatrix}.
\]
Require \(p>0\). In the lower triangle of \(zz^*/p\), round each real
and imaginary part to a nearest integer and use Hermitian symmetry for
the upper triangle. Write \(T\) for that rounded matrix and \(r\) for
its dimension. Each off-diagonal rounding error has modulus at most
\(1/\sqrt{2}\), and each diagonal error is at most \(1/2\).
Every absolute row sum of \(T-zz^*/p\) is therefore at most \(r\).
Consequently
\[
 H-T-rI \ \preceq\ H-zz^*/p .
\]
Repeat on the integer matrix on the left. Positive pivots down to the
last scalar prove positivity of the original matrix by the Schur
complement criterion. The verifier checks bounds before multiplying
pivot entries in fixed-width arithmetic. The common coupling matrix
uses the same elimination, bringing the total to 601,475 local checks
and one shared check. Appendix~\ref{app:verifier} lists the complete verifier.
The accompanying Lean package checks the integer diagonals independently,
using a proved real symmetric Schur test on the realification. Its central
witnesses use a stronger auxiliary allowance; Lean proves that its
difference from \(R\) is positive semidefinite.

\paragraph{Boundary action and pointwise budget.}
On the half-unit grid, a clipped square with \(c\) corners in \(R_d\)
has area \(\max(0,c-2)/8\) in \(X\)-coordinates. Indeed, the edges of
\(R_d\) run along grid diagonals and its vertices are grid vertices.
Summing \eqref{eq:action} over the 23 gaps and checking the pointwise
norm give, respectively,
\[
 \frac{\mathcal B}{\pi^2}=\frac{587\,145\,653}{98\,304},
 \qquad U=\frac{19\,902\,141}{2\,048}.
\]
Dividing the action by \(U\) in \eqref{eq:area} proves the 24-pair assertion of Theorem~\ref{thm:main} and gives
\begin{equation}\label{eq:constant}
 C_{24}=\frac{587\,145\,653}{955\,302\,768}\,\pi^2 .
\end{equation}

\paragraph{Application to Tang's reported bound.}
Tang combines two 56-pair forms whose coefficients depend on pairs of
distance coordinates. Proposition~5.1 and the inheritance argument
bound the signed norm and give the boundary action. Their ratio gives the reported bound \(C_{\mathrm{Tang}}\approx 6.0657\).
The coarea argument extends this bound to nonorientable isometric
fillings, conditional on Proposition~5.1. Independent verification
requires the supplement described in Appendix~A, which was unavailable
to us.~\cite[Proposition~5.1 and Appendix~A]{tang}

\section{A certificate on ninety-six antipodal pairs}\label{sec:ninety-six}

Take \(n=96\), so the 192 boundary points have successive spacing
\(\pi/96\). The unit intervals \(I_a=(-48+a,-47+a)\) give labels
\(0\le a<96\). The corresponding word \(r=(r_0,\ldots,r_{95})\)
has steps of size at most one and \(r_{96}=95-r_0\). As in
Section~\ref{sec:verify}, its depth is the least distance of any label
from either end of the label range. Signed rotation and reversal give
the symmetries used to enumerate representatives.

\paragraph{Building the form.}
Separate the anchors with even indices from those with odd indices and
coarsen each label by \(a\mapsto\lfloor a/2\rfloor\). Each parity then
has 48 coordinates and steps of size at most one. Start with a certified
48-pair table \(V\) in integer units of \(1/P\), where \(P=2048\).
With \(c=\lfloor a/2\rfloor\) and \(c'=\lfloor b/2\rfloor\), the
numerators of the new weights have the form
\[
 P w_{d,a,b}=E_{d,a,b}+
 \begin{cases}
 V_{d/2,c,c'}+\Delta_{d/2,c,c'},&d\ \text{even},\\
 S_{d,c,c'},&d\ \text{odd}.
 \end{cases}
\]
Here \(\Delta\) adjusts entries inside each parity block and \(E\)
adjusts entries on the 96-label grid. The odd gaps couple the two parity
blocks. Their table \(S\) is built from the 24 odd Fourier modes
\(1,3,\ldots,47\). Each mode has two integer \(3\times3\) factors.
The difference of their Gram matrices supplies the signed coupling,
and their sum supplies its diagonal-block allowance. The gates for
these factors depend on the coarse label's distance from the ends of
the grid. The verifier checks positivity of each rounded Fourier kernel
by exact elimination before combining it with the Gram factors.
The final layer stores 315 entries for \(\Delta\), 432 factor entries,
and 600 entries for \(E\), with symmetry determining repeated entries.

\paragraph{Which profiles require a check?}
At depths 0, 1 and 2 the verifier checks the full 96-coordinate matrix.
There are 43 further symmetry classes of fine-grid corrections that a
deeper word can encounter. All words of depth at least 3 meeting one
of these corrections receive the same direct test. For the remaining
words, the two parity tests and the positive coupling kernel bound
the full matrix by the block argument of Section~\ref{sec:verify}.
In that step rounding an odd-gap entry costs at most \(1/(2P)\);
the full norm budget reserves \(48^2/(2P)\) for the cross-block entries.
The parity check in turn uses the certified bound for \(V\) once the
coarse word is deep enough to avoid the modified entries.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Canonical profiles & Direct, 96 coordinates & Parity, 48 coordinates\\
\midrule
Depth 0 & 48 & \textemdash\\
Depth 1 & 73,602 & 9,154\\
Depth 2 & 35,398,286 & 1,129,830\\
Deeper words meeting a correction & 3,245,568 & 2,172,207\\
\midrule
Total & 38,717,504 & 3,311,191\\
\bottomrule
\end{tabular}
\end{center}
A fine word reaching the parity test has depth at least 3, so its
coarsened parities have depth at least 1. The final row of cases on the
parity side accounts for 46 additional symmetry classes of corrections.
Independent counts of walks with fixed endpoints check the incidences
of the additional classes. The verifier bounds the required norms by integer matrix inequalities.
For example, a diagonal proved for one word can be used for a nearby word
if the available trace slack covers twice the sum of the absolute changes
above the diagonal. Adding the absolute change to both incident diagonal
entries gives a positive semidefinite correction.
The inherited 48-pair certificate itself uses a separate 24-pair table.
That table and its coefficients are included with the 96-pair data.
The compact example in Section~\ref{sec:coupling} has its own weights.

\paragraph{Boundary action and area.}
For a unit bin square let \(m_{d,a,b}=2|R_d\cap(I_a\times I_b)|\).
The sides of \(R_d\) follow grid diagonals and its vertices are grid points, so
\(m_{d,a,b}\in\{0,1,2\}\). Writing \(T_{d,a,b}=Pw_{d,a,b}\),
the exact sum and the verified physical norm budget are
\[
 \frac{\mathcal B}{\pi^2}
 =\frac{\sum_{d,a,b}(96-d)\,T_{d,a,b}\,m_{d,a,b}}{2\cdot96^2P}
 =\frac{2\,395\,288\,871}{98\,304},
 \qquad B=\frac{627\,593}{16}.
\]
An independent integration in vertical slices gives the same rational
action. Dividing by \(B\) in \eqref{eq:area} proves the 96-pair assertion
of Theorem~\ref{thm:main}. The gain over the compact 24-pair example is
\(C_{96}-C_{24}\approx0.064928\). Appendix~\ref{app:replay96} gives
the data and commands for reproducing this calculation.

\section*{Further directions}
AI-assisted optimization golf has improved the finite certificates and yielded
a new state-of-the-art bound. But optimizing the coefficients alone seems
unlikely to reach the conjectured bound of \(2\pi\). The rational cell certificates discussed here
give rational multiples of \(\pi^2\). Equality with \(2\pi\) would
require the multiplier to be \(2/\pi\), which is transcendental. A sequence
of such bounds could converge to \(2\pi\). This route would require
constructing a family of certificates and proving that its gap to
\(2\pi\) tends to zero.

\appendix
\section{Replaying the 96-pair certificate}\label{app:replay96}
\small

The \href{https://github.com/robinarelliott/gromov-filling-area-lean/blob/7125c395d135aa86b8dd447774d25e5e0c7c681e/overnight/2026-11-30-six-hours/filling-area-replay.zip}{versioned replay archive}
(\texttt{filling-area-replay.zip}) contains the coefficient files,
the Python and C++ verifiers, and the rules that generate the profile lists.
The following three files are also deposited under \texttt{anc/}. They specify successive layers relative to the
starting table reconstructed by \texttt{baseline.py}.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Layer & Coefficient file within the archive & Stored integers\\
\midrule
24 pairs & \texttt{correct48d3/parent24.json} & 956\\
48 pairs & \texttt{dualdepth96/parent48.json} & 1,616\\
96 pairs & \texttt{dualdepth96/frontload/proof-scan-00128.json} & 1,347\\
\bottomrule
\end{tabular}
\end{center}
The counts include the coefficient arrays and Gram factors. The three
JSON files together occupy 24,399 bytes and also record the rational
budgets and verification metadata. The 96-pair file has SHA-256 digest
\begin{center}\footnotesize\ttfamily
c2c806a7b9943577f1bc7c8e8e5a6040efbf7f7a04377dadda07b6f2b8630ac1
\end{center}

Extract the archive into an empty directory. With Python 3.11, NumPy,
SciPy, Clarabel and a C++17 compiler, run the following commands there.
The generated lists used by this certificate occupy about 7~GiB.
\begin{Verbatim}[fontsize=\small]
python3.11 prepare_replay.py --audit-lists
python3.11 replay_certificate.py --baseline --workers 4
python3.11 geometry_check.py dualdepth96 \
    dualdepth96/frontload/proof-scan-00128.json
\end{Verbatim}
The first command builds the native routines and checks the counts of
canonical words. The second verifies the starting certificate, the
inherited layers and the 96-pair norm bound. The third integrates the
reconstructed boundary action independently. Its action and budget,
in physical units, are \(2395288871/98304\) and \(627593/16\).

The replay transcript (\texttt{anc/prestrict-dual128.log})
records a second verification of the winning 96-pair coefficients, starting
at the first profile. It was completed after the search record in the archive.
The 96-pair
checks use exact integer arithmetic for the decisive inequalities.
The \proofrepo{Lean formalization} verifies the full 24-pair theorem.
For 96 pairs, Lean verifies the boundary action, the endpoint profiles,
the parity coupling, and selected interior profiles. The Python/C++
replay verifies the exhaustive 96-pair norm bound.

\clearpage
\section{Reconstructing the 24-pair weights}\label{app:data}
\small

Sort the 391 nonexceptional keys of Section~\ref{sec:coupling}
lexicographically. Read one selector byte \(b\) per key from the Base64
string below, ignoring line breaks. All indices start at zero.
Let \(t=S_{b\bmod 80}\) and write \(t=26q+k\), with \(0\le k<26\).
The integer numerator is
\[
  \begin{cases}
    \phantom{-}\operatorname{round}(2^{q-3}M_k), & b<80,\\
    -\operatorname{round}(2^{q-3}M_k), & b\ge80.
  \end{cases}
\]
Round to the nearest integer, taking the even integer at a tie, and divide the
numerator by \(2048\) to obtain the weight. For example, the first byte is
zero. It selects \(S_0=171=26\cdot6+15\) and \(M_{15}=12541\), so the
first weight is \(8\cdot12541/2048\).

The 16 interpolation nodes \(k\) and their values \(M_k\) are listed in
corresponding columns below.
\begin{verbatim}
 k        0     3     4     6     7      8     10     11
 M_k   8118  8829  8900  9458  9882  10039  10689  10823

 k       12     15     16     19     22     23     24     25
 M_k  11414  12541  13100  14174  14768  15420  15615  16066
\end{verbatim}
Between consecutive listed positions \(u<v\), set
\[
 M_k=\operatorname{round}\!\left(\frac{(v-k)M_u+(k-u)M_v}{v-u}\right)
 \qquad (u<k<v),
\]
using the same nearest-even convention.
The 80 lookup entries \(S_j\), in order, are
\begin{verbatim}
171  173  121  150  203  157  180  187  165  136  247  228  199  205  173  233
223  214  191  169  90  88  116  131  181  161  19  208  212  221  197  220
196  142  109  194  207  144  220  217  218  190  178  164  187  210  200  216
231  215  240  227  246  258  256  235  266  239  335  305  334  312  287  297
290  263  282  248  250  263  261  284  264  269  252  232  195  225  237  245
\end{verbatim}
The selector bytes, in key order, are
{\small
\begin{verbatim}
AAECAwQFVlZXUVhTWVkKCwwNDgEPEA0REhMFFBVmUmZnZxgEGRobBhMOBBEcExAd
HhMfIBMIBWRSFVNTZnFyUlUUFBQUFyMkBCUbJicHFQsQDA4TKBIZBRkFGgkhIWdk
FRYiIiIiKSoDZCsjLA4IIy0NLi4rHygnKC8vUyIaZFVjFRplZGpyAx8JHjAgMTIz
NDUcDTY3LTg2OSgDGxgYBhcSJGQJAwQEA2kYDSkrKi4EDCMDZiElAmZlFxcFVQEG
AQUSEiASGBcFISElFRgFIQByAwgDAiUAByoDAwIXCRZSExQUGXUTDiUbLzo7PD0+
P0BBQkFDRDB/RTMNRkdISDk+SUk0D0oxSzRMIU0QTk1NHjFPRDc3JAQyTCgPKWYC
MDATE1ksAA0vCAgaZxEfAAQxExcHBwQEZC8uEy0jGSobGyMjBRgGGisOFVkCAhkZ
FxgOFA4IFwAsLA4OIQ4BFysIFCUCAiEhFyorFw4DagUAAAMDIg4rFisFFCIhIRcX
IgACCBkODg==
\end{verbatim}
}
The six odd-gap weights are given in Section~\ref{sec:coupling}.

\clearpage
\section{The 24-pair Python verifier}\label{app:verifier}
\normalsize
The following 244-line program verifies the finite certificate in
Section~\ref{sec:verify}. It reconstructs the weights in Appendix~\ref{app:data},
checks their boundary action, and applies the same integer positivity
test to 601,475 profile matrices and one common coupling matrix.
A runnable copy is included in the deposited \texttt{anc/} folder.
With Python 3.11 and NumPy installed, run the following command from that folder.
\begin{verbatim}
python3.11 VerifyTwentyFourPairFrozen16Uniform.py
\end{verbatim}
A successful run prints the four counts in Section~\ref{sec:verify}
and the area multiplier \(587145653/955302768\).
Line numbers refer to the original Python source.
\begin{Verbatim}[fontsize=\footnotesize,numbers=left,numbersep=7pt,
  xleftmargin=2em,breaklines,breakanywhere,breakautoindent=false,
  breakindent=1em]
from fractions import Fraction
from math import isqrt,pi
import base64,json,hashlib
import numpy as np
P=2048
ACTION=Fraction(587145653,98304)
BUDGET=Fraction(19902141,2048)
RATIO=Fraction(587145653,955302768)
def orbit(bins, gap, a, b):
    ca, cb = bins-1-a, bins-1-b
    return min((gap,a,b),(gap,b,a),(gap,ca,cb),(gap,cb,ca),
               (24-gap,b,ca),(24-gap,ca,b),(24-gap,cb,a),(24-gap,a,cb))

def weight_key(gap, a, b):
    depth = min(a,b,47-a,47-b)
    short = min(gap,24-gap)
    if depth<3 or (depth==3 and short<=4):
        bins = 48
    elif depth<6:
        bins = 24
    else:
        bins = 12
    if bins==12 and short%2 and depth>=12:
        return (bins,short,-1,-1)
    width = 48//bins
    return (bins,)+orbit(bins,gap,a//width,b//width)

def boundary_cells(gap):
    # Twice the cell areas inside the pair's boundary parallelogram.
    i,j = np.indices((48,48))
    corners = sum(((abs(i+a-j-b)<=2*gap) &
                   (abs(i+a+j+b-48)<=48-2*gap)).astype(int)
                  for a in (0,1) for b in (0,1))
    return np.maximum(0,corners-2)

positions=(0,3,4,6,7,8,10,11,12,15,16,19,22,23,24,25)
values=(8118,8829,8900,9458,9882,10039,10689,10823,11414,12541,13100,14174,14768,15420,15615,16066)
M=[]
for left,right,a,b in zip(positions,positions[1:],values,values[1:]):
 for k in range(left,right):
  M.append(round(Fraction((right-k)*a+(k-left)*b,right-left)))
M.append(values[-1])
MAP=np.array([171,173,121,150,203,157,180,187,165,136,247,228,199,205,173,233,223,214,191,169,90,88,116,131,181,161,19,208,212,221,197,220,196,142,109,194,207,144,220,217,218,190,178,164,187,210,200,216,231,215,240,227,246,258,256,235,266,239,335,305,334,312,287,297,290,263,282,248,250,263,261,284,264,269,252,232,195,225,237,245])
SEL="AAECAwQFVlZXUVhTWVkKCwwNDgEPEA0REhMFFBVmUmZnZxgEGRobBhMOBBEcExAdHhMfIBMIBWRSFVNTZnFyUlUUFBQUFyMkBCUbJicHFQsQDA4TKBIZBRkFGgkhIWdkFRYiIiIiKSoDZCsjLA4IIy0NLi4rHygnKC8vUyIaZFVjFRplZGpyAx8JHjAgMTIzNDUcDTY3LTg2OSgDGxgYBhcSJGQJAwQEA2kYDSkrKi4EDCMDZiElAmZlFxcFVQEGAQUSEiASGBcFISElFRgFIQByAwgDAiUAByoDAwIXCRZSExQUGXUTDiUbLzo7PD0+P0BBQkFDRDB/RTMNRkdISDk+SUk0D0oxSzRMIU0QTk1NHjFPRDc3JAQyTCgPKWYCMDATE1ksAA0vCAgaZxEfAAQxExcHBwQEZC8uEy0jGSobGyMjBRgGGisOFVkCAhkZFxgOFA4IFwAsLA4OIQ4BFysIFCUCAiEhFyorFw4DagUAAAMDIg4rFisFFCIhIRcXIgACCBkODg=="
def decode():
 keys=sorted({weight_key(d,int(a),int(b)) for d in range(1,24) for a,b in zip(*np.nonzero(boundary_cells(d)))})
 signs=iter(base64.b64decode(SEL,validate=True));out=[]
 for key in keys:
  _,d,a,b=key
  if a==-1:
   w=[1069,3135,4987,6499,7568,8122][d//2]
  else:
   j=next(signs);e,k=divmod(int(MAP[j%80]),26)
   w=(-1 if j>=80 else 1)*round(Fraction(int(M[k]))*Fraction(2)**(e-3))
  out.append(w)
 assert next(signs,None) is None and len(out)==397
 packed=json.dumps([list(k)+[v] for k,v in zip(keys,out)],separators=(',',':')).encode()
 assert len(packed)==7228 and hashlib.sha256(packed).hexdigest()=='b9d493bf5840166177661e9bcc05ff1cbea8b06a36a30882bc7087b1ffdc526c'
 return out
WEIGHTS=decode()
def weight_tables():
    entries = [(d,a,b,weight_key(d,a,b),int(boundary[a,b]))
               for d in range(1,24) for boundary in [boundary_cells(d)]
               for a,b in zip(*np.nonzero(boundary))]
    keys = sorted({key for _,_,_,key,_ in entries})
    values = dict(zip(keys,WEIGHTS,strict=True))
    tables = {n:np.zeros((24,n,n),dtype=np.int64) for n in (12,24,48)}
    by_cell = {}
    twice_action = 0
    for d,a,b,key,area in entries:
        value = values[key]
        twice_action += (24-d)*area*value
        depth = min(a,b,47-a,47-b)
        for bins,threshold in ((48,0),(24,4),(12,6)):
            if depth>=threshold:
                cell = (bins,d,a*bins//48,b*bins//48)
                assert by_cell.setdefault(cell,value)==value
                tables[bins][cell[1:]] = value
    assert Fraction(twice_action,2*48**2*P) == ACTION
    assert ACTION/BUDGET == RATIO
    return tables

def canonical(rows, bins):
    """Select lexicographic minima under signed rotations and reversal."""
    size = rows.shape[1]
    twice = np.concatenate((rows, bins-1-rows),axis=1)
    keep = np.ones(len(rows),dtype=bool)
    positions = np.arange(size)
    for step in (1,-1):
        for shift in range(2*size):
            if step==1 and shift==0:
                continue
            indices = np.flatnonzero(keep & (twice[:,shift]==rows[:,0]))
            if len(indices):
                columns = (shift+step*positions)%(2*size)
                difference = twice[indices[:,None],columns]-rows[indices]
                first = np.argmax(difference!=0,axis=1)
                keep[indices[difference[np.arange(len(indices)),first]<0]] = False
    return rows[keep]

def profiles(size, bins, step, least, root, width=1):
    """Root an integer walk, and retain only which width-cell each step enters."""
    finish = bins-1-root
    def extend(rows, lower, upper):
        j = rows.shape[1]
        if j==size:
            yield canonical(rows,bins//width)
            return
        left = np.maximum(np.maximum(least,lower-step),finish-step*(size-j))
        right = np.minimum(np.minimum(bins-1-least,upper+step),finish+step*(size-j))
        parts, lows, highs = [], [], []
        for digit in range(int(left.min())//width,int(right.max())//width+1):
            a = np.maximum(left,width*digit)
            b = np.minimum(right,width*(digit+1)-1)
            use = np.flatnonzero(a<=b)
            if len(use):
                parts.append(np.column_stack((rows[use],np.full(len(use),digit,dtype=np.int8))))
                lows.append(a[use])
                highs.append(b[use])
        if parts:
            children = np.concatenate(parts)
            low,high = np.concatenate(lows),np.concatenate(highs)
            for start in range(0,len(children),16000):
                sl = slice(start,start+16000)
                yield from extend(children[sl],low[sl],high[sl])
    initial = np.array([root],dtype=np.int8)
    yield from extend(initial[:,None]//width,initial,initial)

def skew_matrices(table, profiles):
    size = profiles.shape[1]
    i, j = np.triu_indices(size, 1)
    matrices = np.zeros((len(profiles), size, size), dtype=np.int64)
    matrices[:, i, j] = table[j - i, profiles[:, i], profiles[:, j]]
    matrices[:, j, i] = -matrices[:, i, j]
    return matrices

K=2**20
def init_int(count,n):
 a=np.broadcast_to(np.eye(n,3,dtype=np.int64),(count,n,3)).copy()*K
 return a,np.zeros_like(a)
def matvec(re,im,x,y):
 return (re@x-im@y+K//2)//K,(re@y+im@x+K//2)//K
def isweeps(re,im,x,y,num):
 rr=re.copy();n=re.shape[1];ii=np.arange(n)
 rr[:,ii,ii]+=(np.abs(re)+np.abs(im)).sum(2)
 # The following row bound guards the int64 matrix products and squared lengths.
 mx=int((np.abs(rr)+np.abs(im)).sum(2).max())+2
 assert 6*mx*mx<2**63 and (K+1)*mx<2**62
 for _ in range(num):
  a,b=matvec(rr,im,x,y);q=(a*a+b*b).sum(2)
  roots=np.fromiter(map(isqrt,q.flat),dtype=np.int64,count=q.size).reshape(q.shape)
  roots=np.maximum(roots,1)[:,:,None]
  x=(K*a+roots//2)//roots;y=(K*b+roots//2)//roots
 return x,y
def schur(re,im,diagonal,precision=32):
 count,n=diagonal.shape
 R=precision*(diagonal[:,:,None]*np.eye(n,dtype=np.int64)-re)
 S=-precision*im
 ids=np.arange(count)
 for m in range(n,0,-1):
  p=R[:,0,0];ok=(p>0)&(np.abs(R).max((1,2))<2**30)&(np.abs(S).max((1,2))<2**30)
  if not ok.all():
   ids,R,S,p=ids[ok],R[ok],S[ok],p[ok]
   if not len(ids):break
  if m==1:break
  x=R[:,1:,0,None];y=S[:,1:,0,None];q=p[:,None,None]
  R=R[:,1:,1:]-(x*x.transpose(0,2,1)+y*y.transpose(0,2,1)+q//2)//q
  S=S[:,1:,1:]-(y*x.transpose(0,2,1)-x*y.transpose(0,2,1)+q//2)//q
  jj=np.arange(m-1);R[:,jj,jj]-=m-1
 good=np.zeros(count,bool);good[ids]=True
 return good
def proof_batch(re,im,limit,can_split=None):
 n=im.shape[1];count=len(im)
 if can_split is None:can_split=np.zeros(count,bool)
 rx=np.broadcast_to(re,im.shape)
 x,y=init_int(count,n);ix=np.arange(count);out=np.zeros(count,bool)
 for it,sweeps in enumerate((28,220,2400,18000)):
  if not len(ix):break
  x[ix],y[ix]=isweeps(rx[ix],im[ix],x[ix],y[ix],sweeps)
  aa,bb=matvec(rx[ix],im[ix],x[ix],y[ix])
  d=np.maximum(0,((x[ix]*aa+y[ix]*bb).sum(2)+K//2)//K)
  pad=(limit[ix]-d.sum(1))//n;d+=pad[:,None]
  good=schur(rx[ix],im[ix],d)
  out[ix[good]]=True
  ix=ix[~good & ((~can_split[ix]) | ((it==0)&(pad>=0)))]
 return out




def core_blocks(coarse):
 i=np.arange(12);d=2*i[None,:]+1-2*i[:,None];C=np.sign(d)*coarse[abs(d),5,5]
 for gap in range(1,24,2):
  cells=boundary_cells(gap).reshape(12,4,12,4).sum((1,3))[3:9,3:9]>0
  assert (coarse[gap,3:9,3:9][cells]==coarse[gap,5,5]).all()
 R=np.array([8204,7912,7094,5792,4096,2120,0,-2120,-4096,-5792,-7094,-7912],np.int64)[abs(i[:,None]-i)]
 block=np.block([[R,C],[C.T,R]])
 assert schur(-block,np.zeros((1,24,24),np.int64),np.zeros((1,24),np.int64),1024).all()
 return coarse[::2],R
def check_batch(table,rows,scale,real=None):
 n=rows.shape[1];factor=1 if real is not None else 2
 if real is None:real=np.zeros((n,n),np.int64)
 for off in range(0,len(rows),160):
  r=rows[off:off+160];im=-skew_matrices(table,r)
  good=proof_batch(real,im,np.full(len(r),int(BUDGET*scale*factor)))
  assert good.all(),r[~good][:3]
CORE_SCALE=P
def verify():
    tables = weight_tables()
    same,allowance = core_blocks(tables[12])
    # Each family check is ordinary 24-anchor Gram arithmetic except for the
    # central parity blocks, which use the certified mixed-block allowance.
    families = [
        (tables[48], [(24,48,2,r,r) for r in range(4)], None, True),
        (tables[24], [(24,24,1,2,2)], None, True),
        (tables[12], [(24,24,1,3,3,2),(24,24,1,4,5,2)], None, False),
        (same, [(12,12,1,r,r) for r in (3,4,5)], allowance, False),
    ]
    for table, runs, real, deduplicate in families:
        seen = set()
        count = 0
        # A short exact signature suffices when many fine profiles give the
        # same matrix. Give equal coefficients the same integer identifier.
        ids = np.unique(table,return_inverse=True)[1].reshape(table.shape)
        ids = ids.astype(np.uint16)
        for args in runs:
            size = args[0]
            i,j = np.triu_indices(size,1)
            for rows in profiles(*args):
                if deduplicate and len(rows):
                    signature = ids[j-i,rows[:,i],rows[:,j]]
                    keep = []
                    for index,keyrow in enumerate(signature):
                        key = keyrow.tobytes()
                        if key not in seen:
                            seen.add(key)
                            keep.append(index)
                    rows = rows[keep]
                if len(rows):
                    check_batch(table,rows,CORE_SCALE if real is not None else P,real)
                    count += len(rows)
        print(f"Checked {count} matrices.",flush=True)
    print(f"Area >= ({RATIO}) * pi^2 = {float(RATIO)*pi*pi:.12f}...")
verify()
\end{Verbatim}

\end{document}